\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{2B5866}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Subsets without isolated vertices},pdfauthor={Jaden Wong},pdfsubject={Boundary tests and equal-response trees}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Tree polynomials \enspace / \enspace Study 10}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Subsets without isolated vertices\par}
\vspace{.55em}
\noindent{\Large Boundary tests and equal-response trees\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05C31}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
We count vertex sets inducing no isolated vertices on trees. How much does a branch reveal when we can measure only the polynomial of a larger tree? We give 3 explicit tests that suffice for every branch. The first equal-order collision with a nonzero response occurs at order 13. Among the 12,486 rooted trees of order thirteen we obtain 12485 distinct responses. We give an infinite construction, an exact finite census, and a separate calculation for trees decorated with private leaves.
\end{abstract}

\section{What an attachment can measure}

Take a finite simple tree $T$. Color a subset of its vertices occupied and the rest vacant. Every occupied vertex needs an occupied neighbor. Vacant vertices are unrestricted. The empty set is included, with weight one. Write
\[
        P_T(x)=\sum_{S\text{ valid}}x^{|S|}.
\]
Thus $P_T(1)$ counts all choices and $[x^j]P_T$ counts choices of exactly $j$ vertices. This definition is independent of any choice of root. When a root is indicated it marks a possible attachment site and has no effect on this ordinary polynomial.

For rooted trees $T,U$ on disjoint vertex sets write $T*U$ for the unrooted tree obtained by joining their roots by one new edge. The endpoints stay distinct. We say $T$ and $T'$ are equivalent if
\[
                 P_{T*U}=P_{T'*U}
          \quad\text{for every nonempty rooted tree }U .
\]
This quantifier concerns a single connecting edge. An operation identifying the roots would impose a different boundary condition.

\begin{thm}\label{main}
Equivalence for vertex sets inducing no isolated vertices can be decided by the 3 trees in Section~\ref{tests}. Over the field of rational functions in $x$, the matrix of all measurements with row index $U$ and column index $T$ has rank exactly 3. Among rooted trees of equal order with at least one successful attachment, the smallest order giving two nonisomorphic rooted shapes with identical measurements is 13.
\end{thm}

The rank assertion holds without any size restriction. The minimum uses a finite exhaustive calculation, for which we give the enumeration argument and executable checks. Equal answers for every attachment do not specify which vertices in different trees should correspond.

\lead{Position in the literature}
The local restrictions fit the framework of $(\sigma,\rho)$-dominating sets used for tree counting by \href{https://arxiv.org/abs/1904.02943}{Rosenfeld}. For background specific to this restriction see \href{https://www.asc.ohio-state.edu/plummer.321/static/publications/resdomTreesFinal.pdf}{A Note on Restrained Domination in Trees, for the related condition on the complement}. We retain cardinality as a variable and ask which rooted inputs all external measurements can separate. \href{https://arxiv.org/abs/1910.06037}{Makowsky and Rakita} study weakly distinguishing graph polynomials, a related question about the prevalence of collisions. Our construction supplies large classes at specified orders. It gives no estimate of the fraction of all trees in such classes.

This paper belongs to a series of ten computations for different local restrictions. They share the method for joining trees and the enumeration software. The test matrices, the leaf calculations and the collision data depend on the restriction. We make no priority claim for the general method or the first examples.

\section{Recovering a core from separated exponents}
Give an $m$-vertex core $H$ positive loads $a_i$ of private leaves and put $y=1+x$. For selected centers $S$, write $I(S)$ for the vertices isolated in $H[S]$. Leaves at vacant centers are forced vacant. Each isolated occupied center needs at least one of its leaves. The contribution from $S$ is
\[
          x^{|S|}\prod_{i\in I(S)}(y^{a_i}-1)
                   \prod_{i\in S\setminus I(S)} y^{a_i}.
\]
\begin{thm}
With known loads $a_i=(m+1)2^{i-1}$, the ordinary polynomial determines the labeled core. Indeed it determines the number of vertices outside any specified $R$ having no neighbor in $R$.
\end{thm}
\begin{proof}
Expand the products by specifying exactly the set $R$ supplying powers $y^{a_i}$. The remaining selected centers $J=S\setminus R$ must be isolated in $H[S]$. Thus $J$ can be any independent subset outside the union $N[R]$ of closed core neighborhoods. The block at offset $\sum_{i\in R} a_i$ has polynomial
\[
             (y-1)^{|R|}\sum_{J\text{ independent in } H-N[R]}
                                      (1-y)^{|J|}.
\]
Its degree is at most $m$. The offsets are separated by at least $m+1$, so each block can be read separately. Divide by the known factor and take the coefficient of $1-y$ in the remaining polynomial. This counts the available vertices.
\end{proof}
Consequently one knows the size of every $N[R]$ and, more strongly, the number of vertices whose closed neighborhood avoids $R$. Taking complements gives the number of closed neighborhoods contained in every set $W$. Subtracting counts of proper subsets in order of increasing size recovers the multiset of closed neighborhoods.
For trees there is a direct labeled edge test. From singleton and pair queries compute the size of $N[i]\cap N[j]$. It equals two exactly for adjacent vertices, since a tree has no triangle and no four-cycle. This completes the reconstruction without assigning the recovered neighborhoods to their centers. For $m=3$ the offsets are multiples of four, so the four coefficients in each block suffice.

\section{Four entries on a severed edge}

Let $a$ be the bit of the branch root and $b$ the bit of a hypothetical parent. Define $F_{ab}$ by summing $x^{|S|}$ over colorings of the branch having root bit $a$. Test all vertices. At the root include one additional neighbor of bit $b$ when applying the rule. Neither the weight nor the validity of that additional vertex belongs to the branch. Use the fixed order
\[
          (A,B,D,E)=(F_{00},F_{01},F_{10},F_{11}).
\]
Thus $B$ describes a vacant root facing an occupied parent. Even a parent with bit zero contributes one to the degree. To close a tree with no external edge, recompute its root test with that edge absent.

For a root with branches $T_1,\ldots,T_s$, form
\[
 H_a(t)=x^a\prod_{i=1}^s
            \bigl(F^{(i)}_{0a}+tF^{(i)}_{1a}\bigr).
\]
Use $g_a(k,d)$ for the zero-one indicator of the rule at a vertex of bit $a$, degree $d$ and $k$ occupied neighbors. In the present case
\[
          g_0(k,d)=1,\qquad g_1(k,d)=[k\ge1] .
\]
\begin{lem}\label{rec}
The recursion and closing formula are
\begin{align*}
 F_{ab}&=\sum_{j=0}^s g_a(j+b,s+1)[t^j]H_a(t),\\
 P_T&=\sum_{a=0}^1\sum_{j=0}^s g_a(j,s)[t^j]H_a(t).
\end{align*}
\end{lem}
\begin{proof}
For fixed root bit the children have no edges between their branches. An occupied child is recorded by one factor $t$. Consequently a coefficient counts precisely the configurations with a specified number of occupied children for which all tests below the root pass. The sole remaining test is at the root. The empty product starts the induction at a leaf. Equal branches occur with multiplicity because vertex subsets on a given tree are counted individually, without quotienting by automorphisms.
\end{proof}

For a one-vertex branch the four entries are $(1,1,0,x)$. For the path of order two rooted at an end they are $(1,1,x^{2},x+x^{2})$. To obtain the latter substitute the former into $H_0=A+tD$ and $H_1=x(B+tE)$, then apply Lemma~\ref{rec}. These give initial examples where all four coordinates can be checked directly.

\begin{prop}\label{join}
Write primes for entries of $U$. Then
\[
               P_{T*U}=AA'+BD'+DB'+EE'.
\]
\end{prop}
\begin{proof}
Condition on the ordered bits at the two ends of the bridge. At opposite ends the bit order is reversed. The two sides test every vertex exactly once and use disjoint sets of weights. The four products follow by summing the cases.
\end{proof}

\section{A finite family of tests}\label{tests}

The local rule gives $A=B$. Retain the column $v(T)=(A,D,E)^{\mathsf T}$ with the entries in this order. The joining identity becomes
\[
       P_{T*U}=r(U)v(T),\qquad r(U)=(A+D,B,E).
\]
The right hand entries here refer to $U$. An occupied parent can affect a root only through the test of that root. In particular, whenever the rule for a root bit is unrestricted, the two entries for that bit coincide. When an occupied root forbids occupied neighbors, $E$ vanishes.

\lead{Reading the trees}
A pair of parentheses encloses the list of encodings of the children. A leaf has code \texttt{()}. For instance \texttt{(()())} has two leaf children, while \texttt{((()))} has a single child with one child of its own. Throughout the computation children are ordered first by size, then by their index in the recursive enumeration. Other sibling orders describe the same unordered tree.

Take the following tests in the displayed order. The columns give the row entries as polynomials, so this is also a reproducible determinant calculation.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lrrr@{}}\toprule Test & $r_1$ & $r_2$ & $r_3$\\\midrule
\texttt{()} & $1$ & $1$ & $x$\\
\texttt{(())} & $1+x^{2}$ & $1$ & $x+x^{2}$\\
\texttt{((()))} & $1+2x^{2}+x^{3}$ & $1+x^{2}$ & $x+x^{2}+x^{3}$\\\bottomrule\end{tabular}\end{center}
Let $M(x)$ be the resulting square matrix. Substituting from Lemma~\ref{rec} and expanding gives
\[
             \det M(x)=x^5,\qquad
             \det M(2)=32 .
\]
This determinant is nonzero at every positive real activity, so numerical answers also suffice to recover the numerical reduced column there.

\begin{proof}[Proof of the rank formula]
If all test answers coincide, $M(x)(v(T)-v(T'))=0$. Since the determinant is nonzero as a polynomial, the columns agree in $\mathbb Q(x)$ and hence coefficient by coefficient. The discarded coordinates are fixed by the displayed relations. Proposition~\ref{join} now gives equivalence.

The factorization through $v$ gives the upper rank bound for all finite submatrices. To attain it, take the same test trees on both sides. The linear map from a reduced column to the transpose of its joining row is an endomorphism of dimension 3. Its image contains the independent transposes of all displayed rows, hence it is invertible. Therefore the reduced columns of the tests are themselves independent. The square measurement matrix on these trees is the product of two invertible matrices.
\end{proof}

The rank bound concerns linear representations. It gives no lower bound of 3 on the number of questions for an arbitrary finite collection of trees. A single polynomial contains many coefficients and can distinguish more than one coordinate on a restricted discrete set.

\lead{Specialization at two}
Here are the integer equations used for formal checking. The vector $w$ is the difference of two reduced columns evaluated at two.
\[
      \begin{pmatrix}1&1&2\\5&1&6\\17&5&14\end{pmatrix}w=0
               \quad\Longrightarrow\quad w=0 .
\]
This implication recovers numerical values only. Polynomial recovery above uses answers as functions of $x$.

\section{Where information is first lost}

There are two natural ways to forget the boundary data. Closing the root forgets where the external edge would be. Keeping the edge but setting $x=1$ forgets size. These operations need not preserve the same distinctions. For example, the path on three vertices has two different rootings, with codes \texttt{(()())} and \texttt{((()))}. Its ordinary polynomial is the same in both cases. In test order, the first unequal answer occurs at \texttt{()}.

\lead{The first loss at activity one}
The smallest same-order pair with equal numerical responses at one and different polynomial responses has order 9. Its codes are
\begin{center}\texttt{((()())(()(()())))}\\\texttt{(((()))(()()(())))}\end{center}
Both numerical vectors are $(52,52,66,70)$. Attaching \texttt{()} separates the two answers. At degree 4 the coefficients are 28 and 29 in the order shown. Thus even knowing the total for every possible attachment can lose size information. The search compares the full vectors within each numerical class.

\lead{First full collision}
Here are two distinct codes with equal, nonzero four-entry vectors, at order 13.
\begin{center}\texttt{((()())((()()))(()()(())))}\\\texttt{(((()))(()()())(()(()())))}\end{center}
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(164,122)\color{ink}\qbezier(22.00,91.00)(16.00,79.50)(10.00,68.00)
\qbezier(22.00,91.00)(28.00,79.50)(34.00,68.00)
\qbezier(70.00,68.00)(64.00,56.50)(58.00,45.00)
\qbezier(70.00,68.00)(76.00,56.50)(82.00,45.00)
\qbezier(70.00,91.00)(70.00,79.50)(70.00,68.00)
\qbezier(154.00,68.00)(154.00,56.50)(154.00,45.00)
\qbezier(130.00,91.00)(118.00,79.50)(106.00,68.00)
\qbezier(130.00,91.00)(130.00,79.50)(130.00,68.00)
\qbezier(130.00,91.00)(142.00,79.50)(154.00,68.00)
\qbezier(76.00,114.00)(49.00,102.50)(22.00,91.00)
\qbezier(76.00,114.00)(73.00,102.50)(70.00,91.00)
\qbezier(76.00,114.00)(103.00,102.50)(130.00,91.00)\color{accent}\put(10.00,68.00){\circle*{6}}
\put(34.00,68.00){\circle*{6}}
\put(22.00,91.00){\circle*{6}}
\put(58.00,45.00){\circle*{6}}
\put(82.00,45.00){\circle*{6}}
\put(70.00,68.00){\circle*{6}}
\put(70.00,91.00){\circle*{6}}
\put(106.00,68.00){\circle*{6}}
\put(130.00,68.00){\circle*{6}}
\put(154.00,45.00){\circle*{6}}
\put(154.00,68.00){\circle*{6}}
\put(130.00,91.00){\circle*{6}}
\put(76.00,114.00){\circle*{9}}\end{picture}\begin{picture}(164,122)\color{ink}\qbezier(10.00,68.00)(10.00,56.50)(10.00,45.00)
\qbezier(10.00,91.00)(10.00,79.50)(10.00,68.00)
\qbezier(58.00,91.00)(46.00,79.50)(34.00,68.00)
\qbezier(58.00,91.00)(58.00,79.50)(58.00,68.00)
\qbezier(58.00,91.00)(70.00,79.50)(82.00,68.00)
\qbezier(142.00,68.00)(136.00,56.50)(130.00,45.00)
\qbezier(142.00,68.00)(148.00,56.50)(154.00,45.00)
\qbezier(124.00,91.00)(115.00,79.50)(106.00,68.00)
\qbezier(124.00,91.00)(133.00,79.50)(142.00,68.00)
\qbezier(67.00,114.00)(38.50,102.50)(10.00,91.00)
\qbezier(67.00,114.00)(62.50,102.50)(58.00,91.00)
\qbezier(67.00,114.00)(95.50,102.50)(124.00,91.00)\color{accent}\put(10.00,45.00){\circle*{6}}
\put(10.00,68.00){\circle*{6}}
\put(10.00,91.00){\circle*{6}}
\put(34.00,68.00){\circle*{6}}
\put(58.00,68.00){\circle*{6}}
\put(82.00,68.00){\circle*{6}}
\put(58.00,91.00){\circle*{6}}
\put(106.00,68.00){\circle*{6}}
\put(130.00,45.00){\circle*{6}}
\put(154.00,45.00){\circle*{6}}
\put(142.00,68.00){\circle*{6}}
\put(124.00,91.00){\circle*{6}}
\put(67.00,114.00){\circle*{9}}\end{picture}\par{\small Roots are marked by larger dots. The codes appear in the same order.}\end{center}
The common vector is given below. Each row lists coefficients in increasing order of degree, starting with the constant term. Trailing zeros are omitted and a lone zero denotes the zero polynomial.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cl@{}}\toprule Entry & Coefficients in ascending order\\\midrule
A & 1, 0, 9, 8, 30, 46, 64, 82, 81, 58, 28, 8, 1\\
B & 1, 0, 9, 8, 30, 46, 64, 82, 81, 58, 28, 8, 1\\
D & 0, 0, 3, 9, 26, 53, 87, 115, 123, 103, 65, 29, 8, 1\\
E & 0, 1, 3, 12, 27, 55, 88, 115, 123, 103, 65, 29, 8, 1\\\bottomrule\end{tabular}\end{center}
The equality is checkable from the codes alone. For detail the next calculation lists the distinct proper branches appearing in these two trees, evaluated at two. In increasing order of size, evaluate each row by multiplying the linear factors for its children and then selecting coefficients according to the two root tests. The last two rows show the roots. These evaluations are an arithmetic check alongside the exact coefficient comparison.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lrrrr@{}}\toprule Branch & $A(2)$ & $B(2)$ & $D(2)$ & $E(2)$\\\midrule
\texttt{()} & 1 & 1 & 0 & 2\\
\texttt{(())} & 1 & 1 & 4 & 6\\
\texttt{((()))} & 5 & 5 & 12 & 14\\
\texttt{(()())} & 1 & 1 & 16 & 18\\
\texttt{((()()))} & 17 & 17 & 36 & 38\\
\texttt{(()()())} & 1 & 1 & 52 & 54\\
\texttt{(()(()()))} & 17 & 17 & 112 & 114\\
\texttt{(()()(()))} & 5 & 5 & 124 & 126\\
\texttt{((()())((()()))(()()(())))} & 116229 & 116229 & 273620 & 273790\\
\texttt{(((()))(()()())(()(()())))} & 116229 & 116229 & 273620 & 273790\\\bottomrule\end{tabular}\end{center}

\section{From one collision to an exponential family}

The two codes above are rooted trees. They could even describe different roots of the same unrooted tree. To obtain an unrooted conclusion, we construct a host in which the position of each attachment can be recovered independently of the polynomial.

\begin{thm}\label{spine}
For each $k\ge1$ there are at least $2^{k-1}$ pairwise nonisomorphic unrooted trees of order $14 k+28$ and diameter $k+27$ with a common polynomial for vertex sets inducing no isolated vertices.
\end{thm}
\begin{proof}
Put $m=13$. On a path mark $k$ consecutive sites and leave exactly $m+1$ edges to an endpoint on either side of the marked interval. Attach one of the displayed rooted trees by an edge at each marked site. A binary word specifies the choices. Each substitution preserves the answer since the rest of the tree rooted at the affected site is a permissible test. Substituting at one site at a time proves equality across the family.

The original path has $k-1+2(m+1)$ edges. Its two endpoints are the unique diametral pair. Indeed each attached vertex lies at distance at most $m$ from its site. For a path from an attachment to a backbone vertex, even the farther end of the backbone is too close to attain the full diameter. Between distinct attachments the distance is at most $2m+k-1$. Within a single attachment it is at most $m-1$.

It follows that any isomorphism maps the original path to itself in one of two directions. It must preserve the attached rooted shapes in this order or in reverse order. Thus at most two words give each unrooted tree. Counting the path vertices and $km$ attached vertices gives the stated order.
\end{proof}

This argument gives even more with one extra invariant. For a branch let $\gamma(T)$ consist of its height, its internal diameter and its sorted degrees after including the parent edge at the root. Height counts edges from the root to a farthest descendant. The parent vertex is excluded from all three statistics. Replacing a branch by another with the same $\gamma$ preserves the degree multiset of the whole tree and its diameter. Indeed a path either stays on one side of the cut or uses the joining edge, and the longest crossing path has length equal to the sum of the two heights plus one.

The first nonzero collision retaining all three invariants occurs at order 13. Here is a witness.
\begin{center}\texttt{((()())((()()))(()()(())))}\\\texttt{(((()))(()()())(()(()())))}\end{center}
Both branches have height 3, internal diameter 6 and the same degrees including the parent edge, given by \[(1,1,1,1,1,1,1,2,2,3,3,4,4).\] Repeating the construction with these two branches gives arbitrary word choices while keeping the degree multiset fixed.

Even without equality of $\gamma$, restrict to words with exactly $\lfloor k/2\rfloor$ copies of the first branch. The multiset of all attached degrees is now fixed. This gives at least
\[
           \frac12\binom{k}{\lfloor k/2\rfloor}
                 \ \ge\ \frac{2^{k-1}}{k+1}
\]
trees with a common polynomial, degree multiset and diameter. The inequality follows because the central binomial coefficient is the largest of the $k+1$ terms summing to $2^k$. This counts indistinguishability even if the observer first measures these two elementary geometric invariants. The argument concerns equality and does not require the common polynomial on the host to be nonzero.

\section{Enumeration and the minimum order}

Generate rooted unordered trees by increasing order. The only tree of order one is the empty child list. At order $n$ enumerate all multisets of previously generated trees whose orders sum to $n-1$, recording a multiset in nondecreasing order of the pair (order, enumeration index). To generate the next child, allow the previous pair again and exclude smaller pairs. Repetition accounts for isomorphic siblings.

\begin{lem}
This procedure returns one representative of every rooted isomorphism class and no duplications.
\end{lem}
\begin{proof}
Deleting the root leaves a multiset of rooted components with roots at its former neighbors. A rooted isomorphism must induce a bijection of these components preserving their rooted types. Conversely any such bijection extends to an isomorphism by matching the roots. Induction therefore identifies precisely one sorted list per class. Every recursive step reduces the remaining vertex budget, so the enumeration terminates.
\end{proof}

\lead{Census}
In the table $T$ counts rooted shapes, $C$ counts ordinary polynomials, $V$ counts four-entry vectors evaluated at one and $F$ counts full polynomial vectors. The last three columns count unordered colliding pairs $P$, the largest full class $L$ and the pairs $G$ surviving the additional requirement of equal $\gamma$. This table includes zero vectors.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lrrrrrrr@{}}\toprule $n$ & $T$ & $C$ & $V$ & $F$ & $P$ & $L$ & $G$\\\midrule
1 & 1 & 1 & 1 & 1 & 0 & 1 & 0\\
2 & 1 & 1 & 1 & 1 & 0 & 1 & 0\\
3 & 2 & 1 & 2 & 2 & 0 & 1 & 0\\
4 & 4 & 2 & 4 & 4 & 0 & 1 & 0\\
5 & 9 & 3 & 9 & 9 & 0 & 1 & 0\\
6 & 20 & 6 & 20 & 20 & 0 & 1 & 0\\
7 & 48 & 11 & 48 & 48 & 0 & 1 & 0\\
8 & 115 & 23 & 115 & 115 & 0 & 1 & 0\\
9 & 286 & 45 & 285 & 286 & 0 & 1 & 0\\
10 & 719 & 105 & 717 & 719 & 0 & 1 & 0\\
11 & 1842 & 231 & 1834 & 1842 & 0 & 1 & 0\\
12 & 4766 & 547 & 4745 & 4766 & 0 & 1 & 0\\
13 & 12486 & 1290 & 12424 & 12485 & 1 & 2 & 1\\\bottomrule\end{tabular}\end{center}
A class of size $b$ contributes $\binom b2$ pairs, while merging that class reduces the number of types by $b-1$. In particular these columns generally answer different questions. At order thirteen 1 classes contain more than one shape. There are 1 equal-response pairs and 1 remain after matching the geometry.

\begin{proof}[Completion of Theorem~\ref{main}]
Group each order by the four polynomial entries from Lemma~\ref{rec}. The enumeration lemma makes this exhaustive. Discard the zero vector when searching for a successful attachment. For a nonzero vector, the invertible test matrix gives at least one nonzero answer. Nonnegative coefficients make this equivalent to existence of a successful attachment. The following counts are the numbers of pairs after this exclusion, in order from one through 13.
\[
                       0,0,0,0,0,0,0,0,0,0,0,0,1 .
\]
They vanish up to the displayed first witness. Section~\ref{tests} proves the equivalence between the comparison of vectors and the original quantifier. This proves the finite minimum by exhaustion.
\end{proof}

\section{How ambiguity depends on height}

Partition order thirteen by height before comparing branches. The columns count trees, full classes, equal-response pairs, pairs with equal geometry as well, and maximum class size within the indicated height.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lrrrrr@{}}\toprule Height & Trees & Classes & Pairs & Geometry & Largest\\\midrule
1 & 1 & 1 & 0 & 0 & 1\\
2 & 76 & 76 & 0 & 0 & 1\\
3 & 924 & 923 & 1 & 1 & 2\\
4 & 2666 & 2666 & 0 & 0 & 1\\
5 & 3405 & 3405 & 0 & 0 & 1\\
6 & 2744 & 2744 & 0 & 0 & 1\\
7 & 1615 & 1615 & 0 & 0 & 1\\
8 & 728 & 728 & 0 & 0 & 1\\
9 & 251 & 251 & 0 & 0 & 1\\
10 & 64 & 64 & 0 & 0 & 1\\
11 & 11 & 11 & 0 & 0 & 1\\
12 & 1 & 1 & 0 & 0 & 1\\\bottomrule\end{tabular}\end{center}
The sum of the pair counts is 1. Subtracting from 1 leaves 0 pairs with different heights. A test recording height alongside every polynomial would distinguish precisely those additional pairs. Recording the remaining parts of $\gamma$ then resolves another 0 pairs within height levels.

A height-one branch must be a star rooted at its center. At height twelve the unique possibility is the path rooted at an end, since one path already consumes all thirteen vertices. Intermediate rows require control of both multiplicity and branching. A recursive geometry computation starts with two zero lengths. Append one plus the height of each child. The maximum length is the new height. The largest sum of two different list positions is the longest path through the root. Taking the maximum with the child diameters gives the diameter. For degrees, concatenate the child degree multisets and insert one plus the number of children for the present root.

\section{The cost of using a single test}

Suppose the unknown branch has order thirteen and only one attachment is permitted. For a fixed $U$, group by $P_{T*U}$. Let $D_U$ count distinct answers and $L_U$ denote the largest answer class. Write $E_U$ for the number of pairs that coincide under this test but differ for at least one other attachment. This is obtained by subtracting 1 from the total number of pairs sharing the answer. Full equivalence always implies equal answers, so the subtraction is exact.

Of the 37 rooted tests through order six, 13 attain the least excess of 98 pairs. One optimal test is \texttt{(()()(()()))}. It gives 12387 distinct answers with maximum class size 2. In particular every single test in this range leaves some ambiguity that the full family resolves.

For a uniform unordered pair of different order-thirteen branches, the probability of avoidable ambiguity under this best single test is therefore $98/\binom{12486}{2}$. This calculation does not assume a distribution on larger trees. It also distinguishes a loss function based on pairs from one based on the largest possible residual class.

The following tables list every test through six vertices. Equal codes never occur twice. The heading $s$ gives the size of the test. The answer for each tree is the full polynomial of the joined graph.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}clrrr@{}}\toprule $s$ & Test & $D_U$ & $E_U$ & $L_U$\\\midrule
1 & \texttt{()} & 3148 & 19943 & 10\\
2 & \texttt{(())} & 6953 & 6954 & 6\\
3 & \texttt{(()())} & 10199 & 2420 & 4\\
3 & \texttt{((()))} & 10209 & 2404 & 4\\
4 & \texttt{(()()())} & 11642 & 855 & 4\\
4 & \texttt{(()(()))} & 11662 & 834 & 4\\
4 & \texttt{((()()))} & 11648 & 848 & 4\\
4 & \texttt{(((())))} & 11662 & 834 & 4\\
5 & \texttt{(()()()())} & 12192 & 293 & 2\\
5 & \texttt{(()()(()))} & 12196 & 289 & 2\\
5 & \texttt{(()(()()))} & 12196 & 289 & 2\\
5 & \texttt{(()((())))} & 12197 & 288 & 2\\
5 & \texttt{((())(()))} & 12202 & 283 & 2\\
5 & \texttt{((()()()))} & 12197 & 288 & 2\\
5 & \texttt{((()(())))} & 12202 & 283 & 2\\
5 & \texttt{(((()())))} & 12201 & 284 & 2\\
5 & \texttt{((((()))))} & 12202 & 283 & 2\\\bottomrule\end{tabular}\end{center}\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}clrrr@{}}\toprule $s$ & Test & $D_U$ & $E_U$ & $L_U$\\\midrule
6 & \texttt{(()()()()())} & 12379 & 106 & 2\\
6 & \texttt{(()()()(()))} & 12383 & 102 & 2\\
6 & \texttt{(()()(()()))} & 12387 & 98 & 2\\
6 & \texttt{(()()((())))} & 12387 & 98 & 2\\
6 & \texttt{(()(())(()))} & 12387 & 98 & 2\\
6 & \texttt{(()(()()()))} & 12383 & 102 & 2\\
6 & \texttt{(()(()(())))} & 12387 & 98 & 2\\
6 & \texttt{(()((()())))} & 12383 & 102 & 2\\
6 & \texttt{(()(((()))))} & 12386 & 99 & 2\\
6 & \texttt{((())(()()))} & 12387 & 98 & 2\\
6 & \texttt{((())((())))} & 12387 & 98 & 2\\
6 & \texttt{((()()()()))} & 12383 & 102 & 2\\
6 & \texttt{((()()(())))} & 12387 & 98 & 2\\
6 & \texttt{((()(()())))} & 12387 & 98 & 2\\
6 & \texttt{((()((()))))} & 12383 & 102 & 2\\
6 & \texttt{(((())(())))} & 12387 & 98 & 2\\
6 & \texttt{(((()()())))} & 12387 & 98 & 2\\
6 & \texttt{(((()(()))))} & 12387 & 98 & 2\\
6 & \texttt{((((()()))))} & 12387 & 98 & 2\\
6 & \texttt{(((((())))))} & 12387 & 98 & 2\\\bottomrule\end{tabular}\end{center}

\section{Adding a second counting rule}

A small family of additional measurements can be effective on a bounded class. Fix the response for vertex sets inducing no isolated vertices and compute another four-entry polynomial vector on exactly the same tree. Compare ordered pairs of vectors. The following table concerns order thirteen. The middle columns give the number of joint classes and the remaining number of indistinguishable pairs. The last column gives the largest joint class.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lrrr@{}}\toprule Second rule & Classes & Pairs & Largest\\\midrule
Independent & 12485 & 1 & 2\\
Maximal independent & 12486 & 0 & 1\\
Dominating & 12486 & 0 & 1\\
Total dominating & 12486 & 0 & 1\\
Dissociation & 12486 & 0 & 1\\
Open packing & 12485 & 1 & 2\\
Two-dominating & 12486 & 0 & 1\\
Restrained & 12485 & 1 & 2\\
Independent [1,2] & 12486 & 0 & 1\\\bottomrule\end{tabular}\end{center}

The second rule uses the same occupied-neighbor convention. Independence forbids occupied edges, while domination requires an occupied neighbor at vacant vertices. Maximal independence combines these two requirements. Total domination requires such a neighbor at all vertices. Two-domination requires two at vacant vertices. Restrained domination requires a neighbor of each color at vacant vertices. Independent $[1,2]$ requires independence and one or two occupied neighbors at every vacant vertex. Dissociation bounds the occupied neighbor count by one at occupied vertices, open packing does so at all vertices, and the no-isolates rule requires a positive count at occupied vertices.

In particular the total dominating rule as a second measurement distinguishes all 12,486 branches here. It does so at every smaller positive order as well. If a pair of shapes of some smaller order had equal joint vectors, put a new unary root above each tree repeatedly until reaching order thirteen. The vectors remain equal by Lemma~\ref{rec}. Removing the newly added roots would recover the original two shapes, so the enlarged shapes would still be distinct. The finite comparison would then contain a collision.

\begin{thm}
With this same partner, a joint collision exists at every order at least 39.
\end{thm}
\begin{proof}
Use the two trees $X_0,X_1$ of order 13 from our first collision. Take trees $Y_0,Y_1$ of order 5 with equal vectors for the partner, encoded by
\begin{center}\texttt{(()()(()))}\\\texttt{(()(()()))}\end{center}
Substitution in the partner version of Lemma~\ref{rec} verifies this equality. Use these partner trees unchanged. Call the resulting second pair $Z_0,Z_1$. The orders within each pair agree and the orders of the two pairs differ.

Form $W_{ij}$ by making $X_i,Z_j$ the two children of a new root. These four trees are distinct as rooted shapes because the sizes identify the two children. Make one more root and compare the two lists of children
\[
           (W_{00},W_{11})\qquad\text{and}\qquad(W_{01},W_{10}).
\]
The multisets of child shapes differ. For the first rule one may change the first index freely in each child, since the $X$ responses agree. This makes the two multisets of responses equal. For the second rule one can change the second index freely by the same reasoning. Applying the root recursion in each case proves joint equality. Counting the three new roots and the four lower branches yields 39 vertices. Extending by unary roots gives every larger order.
\end{proof}

Thus the least joint collision order lies between fourteen and 39 inclusive. This upper bound uses a construction, with no assertion that it is sharp. The argument works even if a resulting response vanishes. The comparison program \texttt{anc/cross.py} gives all nine pair counts by grouping the two vectors together and summing the binomial class counts.
\section{Arithmetic, checks and scope}

\lead{An exact integer representation}
Set $b=2^{22}$. Store $\sum_j a_j x^j$ as $\sum_j a_j b^j$. A branch of at most thirteen vertices joined to a test of at most six has at most nineteen vertices. Every coefficient of a counting polynomial is at most $2^{19}$, because it counts a subset of all binary colorings. Thus base-$b$ digits recover the coefficients, including zeros after padding to a common length. All calculations up to the comparison are sums and products of nonnegative terms evaluating the recurrences. They can be performed directly on unbounded integers. Determinants with signs are calculated separately.

The digit bound matters. For example $b$ as a constant polynomial and $x$ have equal values at $b$. The former has an out-of-range coefficient. A larger search would require checking the bound again. In particular the unbounded construction in Theorem~\ref{spine} uses polynomial identities, without extrapolating from a numerical encoding.

\lead{Independent finite checks}
The accompanying program also traverses every subset directly on every generated tree through order eight. For each mask it constructs the occupied neighbor counts from the edge list. It tests all vertices below the root, then checks the root under the two parent bits and under closure. This gives 37238 subset examinations. All six entries agree with the recursive computation. The two methods share the Boolean specification of the local test, so a mistake in that specification could survive the comparison. The explicit formulas and small examples above allow this part to be checked by hand.

\lead{Formal verification}
The included file \texttt{Proof.lean} was checked twice with Lean 4.19.0 using trust level zero and warnings as errors. Its three results have the following scope.
\begin{enumerate}
\item \texttt{recover} proves that the displayed integer system at two has trivial kernel. Its hypotheses are the actual numerical row equations.
\item \texttt{replacement} verifies substitution of equal four-tuples in the natural-number joining expression.
\item \texttt{digitsUnique} proves that two lists of the same length, all entries strictly below $2^{22}$, agree if their packed values agree.
\end{enumerate}
The interpretation of these equations on trees, the polynomial determinant identity, the infinite construction and the enumeration are outside the formal proof. In particular the finite minimum relies on the computation.

\lead{Reproduction}
From the extracted folder run \texttt{python3 anc/check.py} with Python 3.10 or later. Compare its JSON output to \texttt{anc/census.json}. The program uses standard-library integer arithmetic. The first pairs are recorded as parenthesis codes, so their two shapes can be recovered independently of the original enumeration order. The archive includes the Lean source, the manuscript source and a record of the checks.

\lead{Provenance}
Jaden Wong directed the project. OpenAI Codex developed the calculations and prepared the text, code and formal lemmas. No human mathematical review is claimed.
\end{document}